\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,tikz}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Pole stiffness and bulk spin-glass order on hierarchical diamonds},pdfauthor={Yan Ru Pei},pdfkeywords={spin glass, Migdal-Kadanoff lattice, stiffness, overlap, hierarchical lattice}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Pole stiffness and bulk spin-glass order\\on hierarchical diamonds}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 11, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25113496}\end{center}
\begin{abstract}
Consider the zero-field Ising model on hierarchical diamonds with \(n\) parallel branches of length \(b\), at a fixed positive temperature. We bound the mean squared site overlap by an exponential of a sum measuring how often the effective couplings remain small. For independent identically distributed symmetric real couplings and \(2\le n\le b\), this gives exponential decay in the generation without a moment assumption. For \(b=2\) and \(n\ge2\), with the same disorder hypothesis, positive bulk order is equivalent to divergence in probability of the absolute free-energy difference between equal and opposite pole constraints. The sufficiency proof brings general symmetric laws into previously certified concentration estimates. It also yields explicit low-temperature bounds for discrete disorder.
\end{abstract}

\section{Introduction}

Does the energy cost of reversing a boundary condition detect spin-glass order in the bulk? On a hierarchical diamond a boundary condition can be imposed at just two sites, the poles. Start with an edge and replace each edge at every generation by \(n\) parallel branches of \(b\) edges in series. A bulk observable samples exponentially many vertices, most of them added in the last few generations. It is therefore important to distinguish correlation of the poles from order measured by two independent samples on the whole graph.

We consider zero field, independent identically distributed real couplings and one fixed inverse temperature \(0<\beta<\infty\). For two independent Gibbs samples at the same disorder, their site overlap is the spatial average of the products of corresponding spins. We say there is bulk order if the disorder mean of the thermal second moment of this overlap has a positive lower limit as the generation grows. Pole stiffness means that the absolute log ratio of the partition sums for equal and opposite pole spins tends to infinity in probability.

For symmetric coupling laws and \(b=2,\ n\ge2\), bulk order is equivalent to pole stiffness at each temperature. This holds with free poles or with the poles identified, meaning that their spins agree and they count once in the site average. A positive upper limit of the disorder-averaged second moment already suffices. For symmetric laws with \(2\le n\le b\), that second moment decays exponentially in the generation for either convention. Thus at \(n=b=2\) both order and stiffness fail. This includes the borderline \(n=b\), where the volume grows quadratically in the distance between the poles. There is no integrability requirement on the couplings. These graphs have exact independent subdiamonds. The result does not decide order on a Euclidean square lattice.

The proof has two directions. To prove necessity we measure the largest absolute mean of each interior spin over choices of pole signs. Collet and Eckmann \cite[Section VII]{CE} developed the two-coefficient recursion for these means. Okuyama and Ohzeki \cite[Section IV, Lemmas 14 and 15]{OO} use the same influence and conditioning on the vertices separating large cells to prove absence from tight effective couplings in their Gaussian analysis. We charge a loss at a single junction in each branch. An estimate on the second moment of the total influence controls its dependence on the effective coupling in the same cell. If stiffness fails, there is a bounded interval about zero holding a fixed positive mass at infinitely many scales. The losses on just those scales force the overlap second moment to zero, even if the remaining mass escapes. An electrical comparison \cite[Section 11.5]{RD} then treats all symmetric laws in dimension at most two.

In the other direction, stiffness alone gives no decay rate for the probability of a small coupling. It also leaves open a high probability of two large magnitudes being nearly equal. We show that, for length-two branches and \(n\ge3\), stiffness forces the largest probability of an interval of length one for the signed effective coupling (half the pole log ratio) to decay geometrically. At three branches we reflect separated lists of possible coupling values, controlling the cost of small exceptional sets. With more branches we increase the physical interval width by restarting a finite concentration estimate. These arguments use the existing finite arithmetic bounds for discrete couplings \cite{three,threev,four}. The resulting decay makes the probabilities of small magnitudes and near ties at fixed tolerance summable, as required for the transfer to bulk order \cite{transfer}.

Okuyama and Ohzeki \cite[Theorems 1 and 2]{OO} characterize the existence of an ordered temperature range for Gaussian couplings by a growth exponent at zero temperature. Here the input and conclusion concern the \emph{same} positive temperature. The criterion does not locate a critical temperature or require monotonicity in temperature.

\section{Definitions and results}

Let \(b,n\ge2\) be integers, \(d=bn\), and \(A=n(b-1)/(d-1)\). A generation-\(j\) diamond has two poles and \(A(d^j-1)\) interior vertices. A generation-\((j+1)\) diamond consists of \(n\) parallel strings of \(b\) independent generation-\(j\) diamonds, with the terminals joined as in Figure~\ref{fig:loss}. Its volume exponent is \(\log d/\log b\). Take Ising spins \(\sigma_x\in\{-1,1\}\) and weights
\[
 \exp\Big(\beta\sum_{xy}J_{xy}\sigma_x\sigma_y\Big)
\]
on the microscopic edges, with iid almost surely finite real \(J_{xy}\). Denote disorder expectation by \(\E\) and Gibbs expectation by \(\langle\cdot\rangle\). Two replicas \(\sigma,\tau\) are independent conditional on the same bonds and pole convention. Put
\[
 R_N=|V_N|^{-1}\sum_{x\in V_N}\sigma_x\tau_x,\qquad
 B_N=\E\langle R_N^2\rangle
 =|V_N|^{-2}\sum_{x,y\in V_N}\E\langle\sigma_x\sigma_y\rangle^2 .
\]
Here \(V_N\) is the vertex set at generation \(N\). Free poles have no constraint. Identified poles have equal spin and count as a single vertex. We also allow fixed pole signs where specified.

At fixed bonds the partition sum with poles fixed at \(s,t\in\{-1,1\}\) has the form \(Z_j(s,t)=c_j\exp(\xi_j st)\) by global spin symmetry. Thus the pole log ratio is \(2\xi_j\) and the free-pole correlation is \(\tanh\xi_j\). Set
\[
 u_j=\E e^{-2|\xi_j|},\quad U_N=\sum_{j=0}^{N-1}u_j^2,\qquad
 Q_h(X)=\sup_{z\in\mathbb R}\Prob(z<X\le z+h).
\]

\begin{theorem}[Loss of influence]\label{thm:loss}
For every iid real bond law and all \(0<\beta<\infty\),
\begin{equation}\label{eq:loss}
 B_N\le C_{b,n}\exp\big(-U_N/(16b)\big).
\end{equation}
This holds with free, fixed or identified poles. If the law is symmetric and \(n\le b\), then \(B_N\le C_{b,n}e^{-aN}\) for some \(a>0\) depending on \(b,n,\beta\) and the law.
\end{theorem}

\begin{theorem}[Criterion at a fixed temperature]\label{thm:criterion}
Suppose \(b=2\), \(n\ge2\), and the bond law is symmetric. For fixed \(0<\beta<\infty\) the following are equivalent, with free or identified poles for \(B_N\).
\begin{enumerate}
\item \(\limsup_N B_N>0\).
\item \(\liminf_N B_N>0\).
\item \(\sum_{j\ge0}u_j^2<\infty\).
\item \(|\xi_j|\to\infty\) in probability, equivalently \(\E\tanh^2\xi_j\to1\).
\item \(Q_1(\xi_j)\le C\theta^j\) for some \(C<\infty,\ 0<\theta<1\).
\end{enumerate}
For \(n=2\) all five conditions are false.
\end{theorem}

The first theorem gives \(1\Rightarrow3\), and \(3\Rightarrow4\) follows by bounding \(\Prob(|\xi_j|\le M)\) by \(e^{2M}u_j\). Condition 5 implies 4 by covering a bounded interval with unit intervals. We prove \(4\Rightarrow5\) for \(n\ge3\) in Sections~\ref{sec:four} and \ref{sec:three}, and \(5\Rightarrow2\) in Section~\ref{sec:transfer}. In the two-branch case the proof of Theorem~\ref{thm:loss} gives \(\inf_j u_j>0\), excluding even condition 4 by boundedness of \(e^{-2|\xi_j|}\).

\begin{corollary}[Sufficient inverse temperatures]\label{cor:temperature}
In Theorem~\ref{thm:criterion} write \(c=(\log2)/2\). Each row gives sufficient conditions for bulk order.
\begin{center}
\begin{tabular}{cll}
Branches & Law & Condition\\ \hline
\(3\) & Symmetric, supported on odd integers & \(\beta\ge134c\)\\
\(3\) & Fair unit signs & \(\beta\ge109c\)\\
\(3\) & Symmetric, atomless & All sufficiently large \(\beta\)\\
\(n\ge4\) & Symmetric, \(\Prob(J=0)=0\) & All sufficiently large \(\beta\)\\
\(n\ge4\) & Symmetric, \(j_*=\operatorname{ess\,inf}|J|>0\) & \(\beta j_*>163c/3\)
\end{tabular}
\end{center}
\end{corollary}

For comparison, the previous sufficient values were \(185.5c\) and \(122.52c\) in the first two rows \cite[Theorem 1]{threev}, and \(45\) for fair signs with at least four branches \cite[Theorem 1.5]{four}. These bounds concern entry into a regime of order. They need not be sharp.

\section{From boundary influence to a bulk estimate}\label{sec:mass}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.93]
\foreach \r in {-1,0,1}{
 \foreach \col in {0,...,3}{
  \coordinate (p\col) at ({2.8*\col},{1.65*\r*min(1,\col,3-\col)});
 }
 \foreach \i/\j in {0/1,1/2,2/3}{
  \draw[black!62,thick] (p\i)--(p\j);
  \path (p\i)--(p\j) node[midway, fill=white,draw=black!55,rounded corners=2pt,inner xsep=5pt,inner ysep=3pt,font=\small] {\(D_j\)};
 }
 \foreach \i in {1,2}{\fill (p\i) circle[radius=1.9pt];}
}
\draw[blue!70!black,very thick] (p0)--(p1)--(p2);
\path (p0)--(p1) node[midway,fill=white,draw=blue!70!black,rounded corners=2pt,inner xsep=5pt,inner ysep=3pt,font=\small] {\(D_j\)};
\path (p1)--(p2) node[midway,fill=white,draw=blue!70!black,rounded corners=2pt,inner xsep=5pt,inner ysep=3pt,font=\small] {\(D_j\)};
\fill[blue!70!black] (p1) circle[radius=2.7pt] node[above=3pt]{\(Y\)};
\fill (p0) circle[radius=2pt] node[left=2pt]{\(s\)};
\fill (p3) circle[radius=2pt] node[right=2pt]{\(t\)};
\end{tikzpicture}
\caption{A parent with \(n=b=3\). Each box is an independent generation-\(j\) diamond. The mean at the first junction \(Y\) is controlled by the two adjacent effective couplings. The estimate uses one such junction per branch.}\label{fig:loss}
\end{figure}

\subsection{A local loss}

For an interior site \(x\) the conditional mean at fixed pole spins \(s,t\) has the form \(a_xs+c_xt\) by global spin flip. Put \(f_x=|a_x|+|c_x|\), the maximum of its modulus over \(s,t\). In particular \(0\le f_x\le1\). Write
\[
 F_j=d^{-j}\sum_x f_x,\qquad T_j=d^{-j}\sum_x |c_x|,
 \qquad W_j=e^{-2|\xi_j|},
\]
summing only over interior sites. Reflection interchanges the two coefficients and preserves the effective coupling in law jointly with this interchange. Hence \(\E[W_j T_j]=\E[W_j F_j]/2\).

Given the junction spins and parent poles, the child interiors are independent. Averaging the conditional means over junction spins can only decrease each old \(f_x\). For the first junction \(Y\) in any branch, sum out the child interiors. Conditional on the other junctions and parent poles, the magnitude of its mean is at most
\[
 \tanh\big(|\xi_j^{(1)}|+|\xi_j^{(2)}|\big)
 \le 1-W_j^{(1)}W_j^{(2)},
\]
where the superscripts refer to the first two children of that branch. This bound survives averaging over the other junctions. Thus each old site of the first child has new influence at most
\(
 |a_x|+|c_x|(1-W_j^{(1)}W_j^{(2)}).
\)

Let \(D\) be the total decrease in influence over old interiors, divided by \(d^{j+1}\). Let \(Y_*\) be the contribution of the new junctions with this same normalization. We have
\begin{align}
 F_{j+1}&=\frac1d\sum_{i=1}^d F_j^{(i)}-D+Y_*,
 &0\le Y_*&\le A(d^{-j}-d^{-j-1}),\label{eq:mass}\\
 \E D&\ge \frac{n}{d}\E[W_j T_j]\E W_j
 =\frac{u_j}{2b}\E[W_j F_j].\label{eq:cost}
\end{align}
The product uses independence of two different children. Within one child \(W_j\) and \(F_j\) may be strongly dependent.

\subsection{Joint contraction of the first two moments}

Put \(t_j=A d^{-j}\), \(G_j=F_j+t_j\), and \(m_j=\E G_j\). The extra term accounts for all later junctions since the upper bound for \(Y_*\) is \(t_j-t_{j+1}\). Thus
\[
 0\le G_{j+1}\le d^{-1}\sum_{i=1}^d G_j^{(i)}-D .
\]
For one step suppress \(j\), use primes for the next level, and let \(v^2=\Var G\). By \eqref{eq:cost} and \(|\operatorname{Cov}(W,F)|\le v\),
\[
 m-m'\ge\E D\ge\frac{u}{2b}\big(u(m-t)-v\big),\qquad
 \E[(G')^2]\le m^2+v^2/d .
\]
The second bound follows by dropping \(D\) and using independence in the average.

Define \(H_j=\E G_j^2+m_j^2+t_j^2\). Since \(m'\le m\), we have
\begin{align*}
 H-H'&\ge(1-1/d)v^2+\frac{u^2m^2-umv-u^2mt}{2b}+(1-d^{-2})t^2\\
 &\ge\left(1-\frac1d-\frac1{2b}\right)v^2+\frac{u^2m^2}{4b}
 +\left(1-d^{-2}-\frac{u^2}{2b}\right)t^2
 \ \ge\ \frac{u^2}{8b}H .
\end{align*}
Indeed \(umv\le u^2m^2/4+v^2\), \(mt\le m^2/4+t^2\), \(d\ge4\), \(b\ge2\), \(u\le1\), and \(H=v^2+2m^2+t^2\). At generation zero there are no interior sites, so iteration gives
\begin{equation}\label{eq:m}
 m_j^2\le H_j\le 3A^2\exp(-U_j/(8b)).
\end{equation}

\subsection{Conditioning on the separating vertices}

View the generation-\(N\) diamond as \(d^k\) cells of generation \(\ell=N-k\) joined along a generation-\(k\) skeleton. Skeleton vertices are a fraction \(O_{b,n}(d^{-\ell})\) of the vertices. Ordered pairs within a single cell interior are a fraction \(O_{b,n}(d^{-k})\) of the pairs. For two sites \(x,y\) in distinct cell interiors, conditioning on the skeleton gives
\[
 |\langle\sigma_x\sigma_y\rangle|\le f_x f_y.
\]
This holds also for fixed or identified poles, since the conditional law within each interior depends only on its endpoints. Since each \(f_x\le1\), the same bound applies to the square. Summing and using independence of the bond sets of different cells bounds the expected contribution before normalization by \(d^{2k}d^{2\ell}(\E F_\ell)^2\). There are at least \(A d^N\) vertices even with identified poles. Consequently
\[
 B_N\le C_{b,n}(d^{-k}+d^{-\ell}+m_\ell^2).
\]
Choose \(k=\lceil U_N/(16b\log d)\rceil\le N\). Then \(d^{-k}\le e^{-U_N/(16b)}\) and \(d^{-\ell}\le d\exp(-N\log d+U_N/(16b))\le d e^{-U_N/(16b)}\), since \(U_N\le N\). Finally \(U_\ell\ge U_N-k\ge U_N/2-1\). Substituting \eqref{eq:m} proves \eqref{eq:loss}.

\section{Absence in dimension at most two}\label{sec:resistance}

Let \(n\le b\) and take a symmetric law. Given the magnitudes, the couplings have a representation using independent fair signs, including an irrelevant sign at every zero. Let \(C_j\) be the effective electrical conductance between the poles with microscopic conductances \(\sinh^2(\beta|J_e|)\). The series--parallel inequality \cite[Theorem 11.17]{RD} gives
\begin{equation}\label{eq:resistance}
 \E_{\rm signs}\tanh^2\xi_j\le\frac{C_j}{1+C_j}.
\end{equation}
This is a free-pole estimate. The variable \(\xi_j\) in \eqref{eq:loss} is defined using both choices of the terminal product regardless of the final boundary condition.

If \(\E C_0<\infty\), a series string has conductance at most the sum of the child conductances divided by \(b^2\), by the arithmetic--harmonic mean inequality. Summing over \(n\) strings gives \(\E C_{j+1}\le (n/b)\E C_j\). For related estimates on the four-edge diamond see Li and Rogers \cite[Section 4.3]{LR}. In \cite[Corollary 11.20]{RD} the strict inequality \(n<b\) yields pole decay with a finite mean. Here a uniform bound away from perfect pole correlation will suffice.

To dispense with the moment condition, increase every microscopic conductance exceeding \(K\) to infinity. By monotonicity the resulting conductance \(\widehat C_j\) dominates \(C_j\). Write
\[
 p_j=\Prob(\widehat C_j=\infty),\qquad
 L_j=\int_{\{\widehat C_j<\infty\}}\widehat C_j\,d\Prob.
\]
Choose \(K<\infty\) so \(np_0^{b-1}\le1/2\). A string has infinite conductance precisely when all its children do. Thus
\[
 p_{j+1}=1-(1-p_j^b)^n\le n p_j^b\le p_j/2 .
\]
If exactly \(r\ge1\) children of a string have finite conductance, the conductance of the string is at most their sum divided by \(r^2\). This includes zero conductances. Its conditional mean is at most \(L_j/((1-p_j)r)\). In bounding the contribution of one string on the event that all strings are finite, drop the finiteness constraints on the other strings. Use \(r=b\) when all children are finite and the union bound \(bp_j\) for the other cases. This gives
\[
 L_{j+1}\le\frac{nL_j}{1-p_j}(1/b+bp_j)
 \le\frac{1+b^2p_j}{1-p_j}L_j .
\]
Since \(L_0\le K\) and \(\sum_jp_j<\infty\), we have \(L_*=\sup_j L_j<\infty\). Equation~\eqref{eq:resistance} and Jensen's inequality conditional on finiteness now imply
\[
 4u_j\ge\E\sech^2\xi_j\ge \E\frac{1}{1+\widehat C_j}
 \ge \frac{(1-p_j)^2}{1-p_j+L_j}
 \ge \frac{(1-p_0)^2}{1+L_*}>0 .
\]
This proves the remaining assertion of Theorem~\ref{thm:loss}. At \(n=b\) the argument gives no decay of the pole correlation itself. For fair unit signs with \(n=b\) even, Okuyama and Ohzeki \cite[Theorem 1 and the discussion following (8)]{OOsign} prove decay of that correlation in mean square by exploiting exact zeros in the recursion.

\section{Four or more branches of length two}\label{sec:four}

From here on \(b=2\) and the law of \(J\) is symmetric. Summing over the junction of a pair in series gives
\begin{equation}\label{eq:ren}
 \xi_0=\beta J,\qquad
 \xi_{j+1}\ \stackrel{\rm law}{=}\ \sum_{i=1}^n X_i\star Y_i,\qquad
 x\star y=\frac12\log\frac{\cosh(x+y)}{\cosh(x-y)},
\end{equation}
with all \(2n\) inputs independent of law \(\xi_j\). Each resulting law is symmetric. For \(c=(\log2)/2\) and \(s(x,y)=\sgn(xy)\min(|x|,|y|)\), the formula gives
\begin{equation}\label{eq:series}
 |x\star y-s(x,y)|\le c,\qquad |x\star y|\le\min(|x|,|y|).
\end{equation}

\subsection{Concentration estimates used below}

We specify the inputs from \cite[Proposition 12.1, proof of Theorem 1.5 and Appendix C]{four}. They concern the recursion, so that one may start them at any generation. Write \(\lambda_0=\log2\).

\begin{enumerate}
\item If \(Q_h(\xi_j)\le3/8\), then for \(r=40,115\), provided \(h-r\lambda_0>0\),
\begin{equation}\label{eq:entries}
 Q_{h-r\lambda_0}(\xi_{j+r})\le
 \begin{cases}
 8781/100000&r=40,\\
 386/100000&r=115.
 \end{cases}
\end{equation}
\item Put \(H_0=8+\sum_{i\ge0}\log(1+\exp[-8(1+\lfloor i/1000\rfloor)])\le417/50\).
If \(Q_{H_0}(\xi_j)\le1/256\), then
\begin{equation}\label{eq:geometric}
 Q_1(\xi_{j+i})\le(499/500)^i/256\qquad(i\ge0).
\end{equation}
\end{enumerate}

For clarity, the first input uses the all-good case \(L=0\) of the cited proposition, with window decrement \(\lambda_0\). Its bound for four branches at an input bound \(q\) is \(C_4(q)\) in the notation of \cite{four}. Starting with \(a_0=37500\), the recurrence \(a_{i+1}=\lceil10^5 C_4(a_i/10^5)\rceil\) is tabulated there in Appendix C. One uses the tabulated upper bound as \(q\) at each step. The second input is the geometric regime of \cite[Section 12, (12.2)]{four}, with starting width from (9.2) there. It uses symmetry and the fact that \((1+\lfloor i/1000\rfloor)(499/500)^i\le1\). In both steps one can condition on the remaining \(n-4\) branches since a translation does not change a concentration function. These uses of the estimates impose no lattice assumption on the input.

\subsection{Increasing the starting width}

\begin{proposition}\label{prop:four}
Let \(n\ge4\) and \(a>163c/3\). There is an \(\epsilon_{a,n}>0\) such that if
\(\Prob(|\xi_k|<a)\le\epsilon_{a,n}\) at some generation \(k\), then condition 5 of Theorem~\ref{thm:criterion} holds.
\end{proposition}
\begin{proof}
First replace all values of modulus less than \(a\) by an independent fair choice of \(\pm a\). With these modified inputs each series output has modulus at least \(a-c\). Conditional on magnitudes, its sign is fair. Condition on the contributions after the first four branches. A half-open interval of length \(h=2(a-c)\) can contain sums from at most six of the sixteen sign vectors for the first four. Indeed two distinct coordinatewise comparable choices change the sum by at least \(h\). The admissible choices form an antichain in the four-dimensional Boolean cube. A uniformly random maximal chain meets it at most once, and visits each specified vector with probability at least \(1/6\). This gives the starting bound \(3/8\).

Write \(h_*=(160/3)\lambda_0\), so \(h>h_*\). From the 40-step row of \eqref{eq:entries}, covering a window by four consecutive windows gives a concentration bound \(4\cdot8781/100000<3/8\) at width \(h'=4(h-40\lambda_0)\). Since
\[
 h'-h_*=4(h-h_*),
\]
after a finite number \(r\ge0\) of repetitions we have width at least \(H_0+115\lambda_0\). Shrink to that width and use the second row of \eqref{eq:entries}. The modified law now has concentration at most \(386/100000\) at width \(H_0\).

Couple all the generation-\(k\) inputs of this finite recursion to their originals. The output changes with probability at most \((2n)^{116+40r}\Prob(|\xi_k|<a)\). Thus
\[
 \epsilon_{a,n}=(1/256-386/100000)(2n)^{-116-40r}
\]
suffices to give \(Q_{H_0}\le1/256\) for the true output. Now apply \eqref{eq:geometric}.
\end{proof}

Escape in probability supplies the hypothesis for any fixed admissible \(a\). When \(\Prob(J=0)=0\), the hypothesis at \(k=0\) holds for all sufficiently large \(\beta\) by continuity from above. When \(\beta j_*>163c/3\) take \(a=\beta j_*\), with no alteration of the input. The strict endpoint is needed for the width increase.

\section{Three branches of length two}\label{sec:three}

At three branches we use a finite comparison of ranks. We spell out how to reach its starting condition from a general symmetric law. In this section the lemma numbers for the rank argument refer to version 2 of \cite{three}.

\begin{proposition}\label{prop:three}
Let \(n=3\). If at some \(k\ge0\)
\begin{equation}\label{eq:trigger}
 \max_{0\le i<4}\Prob\big(|\xi_{k+i}|<(101-i)c\big)\le\delta,\qquad
 \delta=6^{-850},
\end{equation}
then condition 5 of Theorem~\ref{thm:criterion} holds.
\end{proposition}

\subsection{Chains and comparison errors}

A chain of spacing \(h\) is a finite nonempty increasing list with successive gaps at least \(h\). Represent a law by sampling a random chain and then a uniform point in that chain. Its rank profile is
\[
 B(t)=\E\frac{\min(t,r)}r,\qquad t\ge0,
\]
where \(r\) is the chain length. In particular \(Q_h\le B(1)\). A profile is linear between successive integers. We say it is bounded by another with error \(e\) if the first is at most the second plus \(e\) at every integer.

For independent equal input laws with \(h>\log2\) the series operation gives spacing \(h-\log2\) and a profile bounded by \(f(B)=2B-B^2\) \cite[Lemma 3]{three}. We need the following detail when every input chain consists of pairs \(\pm x\) with \(x>0\). Draw an independent candidate larger input \(y\) with uniform mark \(v\) in \([0,1]\). Mark the sites of the other chain uniformly, giving the two sites at each common magnitude the \emph{same} mark. Retain sites \(z\) whose marked magnitude is lexicographically below \((|y|,v)\). If \(R\) sites survive, weight the list by \(2R/r\) and map its sites to \(z\star y\), reversing order if necessary. The two possible orientations of the larger input have equal laws. Each individual mark is uniform and independent of the candidate, so the weighted sampling produces the correct output even with shared marks. The retained sites occur in pairs, and \eqref{eq:series} gives the required spacing.

Indeed the conditional mean of \(R/r\) given \(y,v\) is
\[
 z_0=\Prob(|X|<|y|)+v\Prob(|X|=|y|),
\]
where \(X\) has the input law. This randomized rank is uniform on \([0,1]\), spreading each atom over its jump in the distribution function. The output profile is \(2\E[\min(t,R)/r]\). The corresponding conditional expectation before doubling is at most both \(z_0\) and \(B(t)\). Integration yields \(f(B(t))\). For two profiles differing by an upper error \(e\), the propagated upper bound thus costs at most \(2e\).

For the parallel sum use the partition of the product of three index chains into symmetric saturated chains \cite[Lemmas 4 and 8]{three}. Each step increases one index by one, so physical spacing is preserved. For fixed input lengths the output profile at integer \(t\) is the mass of the \(t\) central ranks of the sum of the three uniform indices. The proof of Lemma 8 writes this quantity in one length \(r\), fixing the others, as
\[
 \sum_{j\ge1}(a_j-a_{j+1})\,\frac{\min(j,r)}r
\]
with \(1\ge a_1\ge a_2\ge\cdots\ge0\). Averaging and replacing one independent input at a time shows that three upper errors of \(2e\) cost at most \(6e\). These bounds use the exact physical chains, with no assumption that different chains occupy disjoint locations.

\subsection{Comparison with the fair-sign recursion}

Let \(A_i\) be the prefix sums of the decreasing list of point masses in the zero-temperature recursion starting at a fair sign, using \(s\) instead of \(\star\) in \eqref{eq:ren}. Interpolate linearly, starting at \(A_i(0)=0\). The reference law is symmetric unimodal on the odd integers at every step \cite[Section 4]{three}. In fact the signed minimum preserves the ordering of magnitude masses, since each mass is multiplied by the sum of the two successive tail probabilities. The convolution assertion follows by decomposing each symmetric unimodal law into uniform laws on centered progressions.

All reference masses occur in equal pairs. At \(t=2m\) the signed minimum has prefix \(f(A_i(2m))\), since its magnitude escapes the first \(m\) positive magnitudes exactly when both inputs do. The physical branch chains constructed with shared marks also have even length, so their profiles are linear between even integers. Consequently an initial error \(e\) against \(A_i\) gives at most \(2e\) against the reference branch profile, including at odd integers.

To see that the parallel comparison recovers \(A_{i+1}\), represent the reference branches as mixtures of centered odd progressions. Their profiles are their ordered mass prefixes, by nesting. For a progression of even length \(r\) the doubled centered indices are \(1-r,3-r,\ldots,r-1\). The sum of three such indices is odd for every length triple. Therefore one can choose the same \(t\) nearest odd sites to zero for every triple when summing central ranks. The averaged profile is exactly \(A_{i+1}\), giving error at most \(6e\). The physical output has a symmetric law, although its individual chains need no longer be symmetric.

\subsection{Restoring symmetric chains}

\begin{proof}[Proof of Proposition~\ref{prop:three}]
Set \(h_i=(101-i)\log2\) for \(0\le i\le4\). At the initial level \(k\) keep magnitudes at least \(h_0/2\), replacing the rest by \(h_0/2\), and take a fair sign. This gives a representation by symmetric pairs with spacing \(h_0\), profile \(A_0\) and total variation distance at most \(\delta\) from the true law.

After each of the first three updates, restore symmetric chains as follows. In a chain of length \(r\) and spacing \(h_i\), retain the sites with \(|x|\ge h_i/2\). Suppose there are \(u\) retained positive and \(v\) retained negative sites. Take the positive part together with its reflection with weight \(u/r\), and the negative part with its reflection with weight \(v/r\). Ignore empty parts. Use the remaining weight for a fresh pair \(\pm h_i/2\). All gaps are at least \(h_i\), including at the origin. Averaged over chains, symmetrization preserves the retained submeasure by symmetry of the output law. Moreover
\[
 \frac{\min(t,2u)+\min(t,2v)}{2r}\le \frac{\min(t,u+v)}r
 \le\frac{\min(t,r)}r .
\]
Thus both the change in total variation and the increase in the profile are bounded by the discarded probability \(p_i\).

Let \(t_i\) denote the total variation distance to the true law and \(e_i\) the upper profile error against \(A_i\) after restoration. Coupling the six inputs, then using \eqref{eq:trigger}, gives
\[
 p_i\le\delta+6t_{i-1},\qquad
 t_i\le6t_{i-1}+p_i,\qquad e_i\le6e_{i-1}+p_i .
\]
Hence \(E_i=t_i+e_i\le18E_{i-1}+2\delta\le20^i\delta\) for \(1\le i\le3\), from \(E_0\le\delta\).

At depth four we no longer require symmetry of individual chains. Couple the auxiliary output maximally to the true law, so that the mismatch probability is at most \(6t_3\). Given a sampled chain, draw the target images of its sites using the conditional kernel of this coupling. Such a kernel can be obtained by keeping the common part of the two measures and redrawing from the normalized residual on a mismatch. Keep all matching sites in one subchain, weighted by their fraction, and put each remaining image in its own singleton with weight \(1/r\). This represents the true law. The matching part contributes at most \(\min(t,r)/r\) to the profile, so the additional cost is at most the mismatch probability. The true law at level \(k+4\) thus has spacing \(97\log2\) and profile bounded by \(A_4+6\cdot20^3\delta\).

\paragraph{Applying the finite comparison.}
We detail the numerical input to ensure that its error tolerance applies to the new starting law. Use the depth-four row in \cite[Sections 4, 5.2--5.4]{three}. The rounded initial profile dominates \(A_4\). At each update the reference uses \(f\) at the integer ranks followed by the parallel rank operation. Rounding the decreasing increments upward to units of \(2^{-40}\) and truncating after total mass one only increases the prefixes. Thus the true upper error is multiplied by at most six per update. Splitting a chain into alternating sites and choosing the subchain in proportion to length doubles the spacing and replaces \(B(t)\) by \(B(2t)\) at integer \(t\), without increasing the error.

There are \(58+20\cdot39=838\) updates. After the first 58 the spacing is at least \(39\log2\). A split at this point and after each subsequent group of 39 steps restores at least \(78\log2\). Two further splits give spacing at least \(312\log2>200\).

Let \(\widehat B\) be the final rounded profile, \(L_0=700/3\) and \(\alpha=9/1400\). For the continuous reference distribution function \(F_c\) of \cite[Section 3]{three}, the entry certificate there in Section 5.4, row \(842\), gives
\[
 \alpha+(1-\alpha)F_c(x/L_0)-\widehat B(2x)\ge 9/1400
 \qquad (0\le x\le2240/3).
\]
The total upper error is at most \(20^3\,6^{839}\delta=20^3/6^{11}<9/1400\). Beyond the indicated range \(F_c(x/L_0)=1\). Consequently the true comparison variable, uniform on \([-r/2,r/2]\) given the chain length \(r\), has magnitude distribution bounded by \(\alpha+(1-\alpha)F_c(x/L_0)\) everywhere.

This is the starting hypothesis for the propagation in \cite[Lemma 5 and Sections 3, 6]{three}. In that lemma the shift parameter is \(1/3\), since the parallel comparison of Lemma 4 there has shift at most one. The comparison branch laws are mixtures of centered uniforms and their magnitude distribution is bounded by the signed-minimum profile by Lemma 3 there. With spacing at least 200, splitting every 100 steps keeps the comparison scale at least \(L_0\gamma^i\) after \(i\) more steps, where \(\gamma=(509/500)2^{-1/100}>1\). Thus, writing \(f_c=F_c'(0+)\),
\[
 Q_1(\xi_{k+842+i})\le (3/2+f_c/2)L_0^{-1}\gamma^{-i},\qquad i\ge0 .
\]
This proves the proposition.
\end{proof}

\subsection{Checking the first four generations}

Escape in probability implies \eqref{eq:trigger} for sufficiently large \(k\). For the temperature bounds take \(k=0\). Let \(E_i^0\) denote the output of the signed-minimum recursion started from the unscaled \(J\), using the same disorder as in \eqref{eq:ren}. Since \(s(x,y)=(|x+y|-|x-y|)/2\) is 1-Lipschitz in the maximum norm, \eqref{eq:series} gives
\[
 |\xi_i-\beta E_i^0|\le d_i c,\qquad d_0=0,\quad
 d_{i+1}=3(d_i+1).
\]
In particular \(d_1,d_2,d_3=3,12,39\), respectively. If \(E_i^0\) has no atom at zero for \(0\le i<4\), then
\[
 \Prob\big(|\xi_i|<(101-i)c\big)
 \le\Prob\big(|E_i^0|<(101-i+d_i)c/\beta\big)\longrightarrow0 .
\]
This covers atomless laws, since taking the smaller of two atomless magnitudes creates no atom and independent convolution preserves atomlessness.

For odd-integer inputs all ideal labels remain odd. We use the one-sided errors of \cite[Section 5.3]{threev}. At positive ideal labels suppose the deviation from the ideal multiple lies in \(c[-L,U]\), with the reflected bound at negative labels. The crude bounds above ensure sign agreement in the range used below. A positive branch has deviation in \(c[-D,U]\) with \(D=L+1\), and a negative branch has the reflected interval. Since \(D\ge U\) in the steps used, a positive output, requiring at least one positive branch, has universal next pair \((3D,U+2D)\). At output label \(+1\) there must also be a negative branch, so the lower deviation improves to \(-(2D+U)c\). Starting at \((0,0)\), the successive pairs are \((3,2),(12,10),(39,36)\) and the losses at \(+1\) are at most \(2c,10c,36c\). Labels of magnitude at least three have a larger lower bound on the physical magnitude by the crude estimate. Thus for \(\beta\ge134c\) the four lower bounds
\[
 \beta,\quad\beta-2c,\quad\beta-10c,\quad\beta-36c
\]
meet \eqref{eq:trigger} with zero exceptional probability. For fair signs the first step is exactly \(\xi_1=a_\beta E_1^0\) with \(a_\beta=\frac12\log\cosh(2\beta)\ge\beta-c\). Starting the same calculation there gives bounds \(\beta,a_\beta,a_\beta-2c,a_\beta-10c\), sufficient for \(\beta\ge109c\).

\section{Transfer to the bulk}\label{sec:transfer}

Suppose condition 5 of Theorem~\ref{thm:criterion} holds, and put \(q_j=Q_1(\xi_j)\). For \(t\ge0\) use
\[
 F_j^*(t)=(2t+1)q_j,\qquad \mathcal Q_j(t)=2(2t+1)q_j.
\]
Covering an interval of length \(2t\) by unit windows, and using two reflected intervals for a magnitude, gives
\[
 \Prob(|\xi_j|<t)\le F_j^*(t),\qquad
 \sup_{y\ge0}\Prob\big(\big||\xi_j|-y\big|<t\big)\le\mathcal Q_j(t).
\]
These are the small-ball hypotheses of \cite[Definition 4.4]{transfer}. In its notation the rates for the spins are
\begin{align*}
 a_k^{\rm s}&=\int_0^\infty\sech^2 t\,\tanh t\,\min(1,\mathcal Q_{k-1}(t))\,dt=O(q_{k-1}),\\
 S_N&=\int_0^\infty2\sech^2 t\,\tanh t\,\min(1,F_N^*(t))\,dt=O(q_N).
\end{align*}
The spin rates are summable and \(S_N\to0\). The required blue rates are also summable, as shown independently at the end of this section. Thus \cite[Corollary 4.7(a)]{transfer} gives \(\liminf_N B_N>0\) for free poles.

For identified poles orient each replica by a global flip so that the common spin is positive. This preserves the squared overlap and gives two independent samples with both poles fixed positive. Choose \(j\) so large that \(a=1-2\sum_{k\ge j}a_k^{\rm s}>0\). By \cite[Theorem 4.6, item 2]{transfer}, the mean squared magnetization under these fixed poles is at least \(a\) at every site of level \(j\), meaning a junction introduced in a generation-\(j\) cell. The number of such sites is \(n(2n)^{N-j}\), so their limiting fraction is \((2n-1)(2n)^{-j}\), also when the common pole is counted once. The mean overlap in this orientation is the average of squared magnetizations. Jensen's inequality therefore gives
\[
 \liminf_N B_N\ge \big(a(2n-1)(2n)^{-j}\big)^2>0 .
\]
This completes the proofs of Theorem~\ref{thm:criterion} and Corollary~\ref{cor:temperature}.

\paragraph{Blue clusters for free poles.}
There is also a direct consequence for the Chayes--Machta--Redner representation of two replicas in \cite{transfer}. Under condition 5, the blue cluster of one pole contains the other pole with probability tending to one. Its expected fraction of the vertices has positive lower limit, whereas the expected fraction in the largest other blue cluster tends to zero. The difference between the densities of the largest blue clusters of positive and negative site overlap has second moment with positive lower limit.

Indeed, with \(\psi(t)=1-(1-(1+e^{2t})^{-1})^2\), the blue rates of \cite[Definition 4.4]{transfer} are
\begin{align*}
 a_k^{\rm b}
 &=\int_0^\infty(-\psi'(t))\min(1,\mathcal Q_{k-1}(t))\,dt
 +\int_0^\infty4e^{-4t}\min(1,F_{k-1}^*(t))^2\,dt,\\
 P_N&=\int_0^\infty\sech^2 t\,\min(1,F_N^*(t))\,dt .
\end{align*}
The kernels have finite first moments and the capped square is bounded by the uncapped first power. Thus \(a_k^{\rm b}=O(q_{k-1})\) and \(P_N=O(q_N)\). Apply \cite[Theorem 4.6, item 4 and Corollary 4.7(b)--(c)]{transfer}.


\begin{thebibliography}{9}
\bibitem{CE}
P. Collet and J.-P. Eckmann.
A spin-glass model with random couplings.
\emph{Comm. Math. Phys.} \textbf{93} (1984), 379--406.
\DOI{10.1007/BF01258536}.

\bibitem{LR}
D. Li and T. D. Rogers.
Asymptotic behavior for iterated functions of random variables.
\emph{Ann. Appl. Probab.} \textbf{9} (1999), 1175--1201.
\DOI{10.1214/aoap/1029962869}.

\bibitem{OOsign}
M. Okuyama and M. Ohzeki.
Absence of spin-glass order on Migdal--Kadanoff hierarchical lattices near three dimensions.
Preprint (2026). \arxiv{2607.15676v1}.

\bibitem{OO}
M. Okuyama and M. Ohzeki.
Existence and absence of spin-glass phases on Migdal--Kadanoff hierarchical lattices: a complete classification.
Preprint (2026). \arxiv{2610.32291v1}.

\bibitem{transfer}
Y. R. Pei.
Positive-temperature spin-glass order on the three-dimensional Migdal--Kadanoff lattice.
Preprint (2026). \arxiv{2609.38220v1}.

\bibitem{RD}
Y. R. Pei.
Dancing with frustration: short-range Ising spin glasses, what is proved, what is believed, and where proofs break.
Version 1 (2026). \DOI{10.5281/zenodo.24061129}.

\bibitem{four}
Y. R. Pei.
Spin-glass order for \(\pm J\) couplings on Migdal--Kadanoff lattices with many branches.
Preprint, version 3 (2026). \DOI{10.5281/zenodo.25025207}.

\bibitem{three}
Y. R. Pei.
Positive-temperature spin-glass order on the three-branch Migdal--Kadanoff lattice with odd-integer couplings.
Preprint, version 2 (2026). \DOI{10.5281/zenodo.25026520}.

\bibitem{threev}
Y. R. Pei.
Positive-temperature spin-glass order on the three-branch Migdal--Kadanoff lattice with odd-integer couplings.
Preprint, version 3 (2026). \DOI{10.5281/zenodo.25026694}.
\end{thebibliography}
\end{document}